\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hmargin=30mm,top=27mm,bottom=28mm,footskip=13mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A Tight Linear Lower Bound for Randomized Hard k-Taxi on HSTs},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Competitive analysis of online taxi dispatch on ultrametrics},
  pdfkeywords={online algorithms, k-taxi, competitive analysis, ultrametrics}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\polylog}{\operatorname{polylog}}
\title{A Tight Linear Lower Bound for\\
Randomized Hard $k$-Taxi on HSTs}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle

\begin{abstract}
For hard $k$-taxi on hierarchically separated trees (HSTs), we prove
a competitive ratio lower bound of $(k+6)/64=\Omega(k)$ for randomized
integral and fractional online algorithms against oblivious inputs.
Together with the upper bound in the revised preprint of Peng and Wu,
this gives the sharp worst-case randomized order $\Theta(k)$ in $k$
alone. The separation from $k$-server is linear versus polylogarithmic,
since randomized $k$-server admits ratio $O(\log^2 k)$ on the same trees.
Every ride on our dyadic binary $4$-HST with $n=2^k+1$ leaves starts
or ends at one depot. We allow any fixed additive constant against the
integral optimum, even for algorithms that know the horizon and input law.
Free rides change the set of at most $k+1$ live leaves among which we
track one vacancy. In $m$ fair trials at a split, the less frequent
child is chosen $m/2-\Theta(\sqrt m)$ times on average. Two crossings
suffice to exploit this imbalance offline.
For prescribed $n$ we obtain $\Omega(\min\{k,\log n\})$, consistent
with the polylogarithmic bound of Gupta, Kumar and Panigrahi when
$k$ and the aspect ratio are polynomial in $n$. The sharp rate for
$n=\poly(k)$ and the existence of an $n$-independent $\poly(k)$ bound
on general metrics remain open.
\end{abstract}

\section{Introduction}

A request gives a pickup $s$ and destination $b$. Dispatch from $u$
costs only $d(u,s)$ for empty travel. The taxi ends at $b$. With
$k$ taxis, taking $s=b$ throughout gives $k$-server. How much harder
is dispatch when passengers can take taxis elsewhere for free?

Fix a finite metric and a common initial multiset of $k$ taxi locations.
An oblivious adversary fixes a finite input $\sigma$ independently of
the algorithm's private coins. Requests arrive one at a time.
Let $\OPT(\sigma)$ be the minimum integral cost given all of $\sigma$.
We ask for
\begin{equation}\label{eq:competitive}
  \E\,\ALG(\sigma)\le c\,\OPT(\sigma)+\beta
  \qquad\text{for every fixed }\sigma,
\end{equation}
where $c\ge0$ and $\beta$ is finite and uniform over horizons for
the given metric, initial multiset and $k$. We average over private coins.

\begin{theorem}\label{thm:taxi}
For each $k\ge1$ there is a dyadic binary $4$-HST on $2^k+1$ leaves
for which \eqref{eq:competitive} requires \mbox{$c\ge(k+6)/64$} for every
randomized integral or fractional online algorithm. Every ride starts
or ends at one depot. The algorithm may know the metric, horizon and
input law, retain arbitrary memory and pay for extra transport.
The bound holds for a common depot start and also for distinct
initial taxi locations.
\end{theorem}

A fractional algorithm has total mass exactly $k$. It can collect
one unit from several sources, paying distance times mass to reach
the pickup, and deposits that unit at the destination. The benchmark
in Theorem~\ref{thm:taxi} remains integral.

\begin{corollary}\label{cor:size}
For every $n\ge3$ and $k\ge1$, some $n$-leaf $4$-HST requires
\[
  c\ge \frac{\min\{k,\lfloor\log_2(n-1)\rfloor\}+6}{64}
     =\Omega(\min\{k,\log n\})
\]
in both models, with all taxis initially at the depot.
\end{corollary}

\subsection{Consequences and prior work}

The lower bound is unconditional. On every $n$-point ultrametric,
the revised preprint of Peng and Wu~\cite[Theorem~1]{PW} gives a
randomized integral algorithm with ratio $O(\min\{k,\log^2 n\})$
and zero additive constant. This upper bound and Theorem~\ref{thm:taxi}
give the sharp worst-case randomized ratio $\Theta(k)$ on HSTs
as a function of $k$ alone.
For two or more servers, Bubeck, Cohen, Lee, Lee and M\k{a}dry~\cite[Theorem~1.1]{BCLLM}
obtain $O(\log^2 k)$ for randomized $k$-server on every HST.
Thus for $k=2^t$ the same trees require $\Omega(2^t)$ for hard taxi
and admit $O(t^2)$ for server.

On some $(k+1)$-point metrics, Bubeck, Coester and Rabani
\cite[Theorem~11 and Proposition~8]{BCR} prove an $\Omega(\log^2 k)$
lower bound for randomized $k$-server. Setting $s=b$ transfers it to
hard $k$-taxi~\cite[Proposition~4]{BCR}. These metrics need not be HSTs.

Coester and Koutsoupias~\cite[Theorem~1]{CK} proved the tight
$2^k-1$ ratio on HSTs against adaptive online adversaries. Their
oblivious lower bound concerns memoryless randomized algorithms.
Buchbinder, Coester and Naor~\cite[Theorems~1(a) and~2(a)]{BCN}
determined the worst-case ratio of deterministic Double Coverage on depth-$d$
HSTs as $\sum_{i=1}^{\min\{k,d\}}\binom{k}{i}$. We allow arbitrary
memory against oblivious inputs.

Let $\Delta$ be the largest distance divided by the smallest positive
one. On finite metrics, Gupta, Kumar and Panigrahi~\cite[Theorem~1.1]{GKP}
give a randomized ratio of $O(\log^3(2\Delta)\log^2(2nk\Delta))$,
with logs bounded away from zero. This is $O(\polylog n)$ for
$k,\Delta\le n^{O(1)}$. Our tree has $n=2^k+1$ leaves and
superpolynomial aspect ratio. A linear lower bound in $k$ is still
compatible with a polylogarithmic upper bound in $n$ alone.
For $n$ polynomial in $k$, Corollary~\ref{cor:size} and the revised
upper bound leave a gap between $\log n$ and $\log^2 n$ on HSTs.

On general metrics, Coester, Huang and Poon~\cite[Theorem~1.1 and
Corollary~1.2]{CHP} give ratios $9^{k-1}$ against adaptive online
adversaries and $81^{k-1}$ deterministically. For oblivious inputs,
Peng and Wu~\cite[Theorem~1]{PW} obtain $O(\min\{k\log n,\log^3 n\})$
on finite metrics, independently of the aspect ratio. Whether a
polynomial in $k$ suffices independently of $n$ remains open.

\subsection{Why one vacancy suffices}

The usual uncovered-point argument~\cite[Proposition~8]{BCR} would
need a server at all but one leaf. Free rides let us change which
leaves are live. When a taxi from another live leaf serves a vacant
pickup and takes the passenger to the depot, we delete the pickup.
The source becomes vacant. A ride out of the depot can add an occupied
leaf. Thus $k$ taxis suffice even if the union of the live sets has
exponential size.

Coester and Koutsoupias~\cite[\S2.4, Theorem~15]{CK} reduce layered
graph traversal to hard taxi by covering each layer with taxis.
The next taxi request can depend on which vertex the searcher visits.
Coester and Tudose~\cite[\S1 and Corollary~6]{CT} explain why this
requires adaptivity and derive a deterministic taxi lower bound.
Here all insertions and deletions are fixed before play.

We draw on two metrical service system constructions of Bubeck,
Coester and Rabani. In one, a path advances while a single point
remains available on the other~\cite[\S\S3.2 and~3.6]{BCR}.
Their HST construction charges for escape from a randomly chosen
subtree and exploits underused branches offline~\cite[\S\S5.1--5.2 and~5.4--5.5]{BCR}.
There the player may wait anywhere in an unchosen subtree. Here only
the inactive child's leftmost leaf, its anchor, stays live. Every call
restores its original singleton. If the vacant left anchor is ever
deleted, the right anchor can supply a taxi at the first such request.

Suppose play is active and the vacancy is in the current parent
just before a fresh toss. The chosen child contains the vacancy
with conditional probability $1/2$. In $m$ trials of the isolated
parent game, a policy that never stops therefore expects $m/2$ hits.
The less frequent child is chosen $m/2-\Theta(\sqrt m)$ times on
average. The offline schedule can exploit this imbalance with at most
two crossings.

In the ratio of expected offline to expected online cost, the saving
is of order $1/\sqrt m$ times the previous ratio. The crossings add
only a term of order $1/m$. Choosing $m$ quadratic in the height
gives an upper bound inversely proportional to the height. A fee for
leaving a subtree lets us count even a trial abandoned midway.

\subsection{Local service and laziness}\label{sec:lazy}

A \emph{lazy} schedule moves only to serve requests and takes a local
taxi whenever possible. For each fixed random tape of an integral
algorithm, a lazy schedule can simulate the algorithm online, retain
its entire history and pay no more over the whole input.

Let $\Phi$ be the minimum cost of matching taxi occurrences between
fleets. Suppose the simulation sends $y$ to pickup $s$, and let
$x$ be its real partner. If no local taxi is available or $x=s$,
the lazy schedule sends $x$ and matches the arrivals. By the triangle
inequality the real cost plus the change in $\Phi$ is at most $d(y,s)$.
Otherwise the lazy schedule takes a taxi at $s$ matched to $y'$.
Matching the arrivals leaves $x$ to pair with $y'$. The same bound
follows from
\begin{equation}\label{eq:exchange}
                  d(x,y')\le d(x,y)+d(y,s)+d(s,y').
\end{equation}
Reoptimizing can only help. If a simulated taxi moves voluntarily,
the real fleet stays put and $\Phi$ increases by at most the distance
moved. Since $\Phi=0$ initially and $\Phi\ge0$ at the end, summing
proves the claim. The argument also applies offline.

\section{The tree and the request sequence}\label{sec:tree}

A $4$-HST is a rooted tree whose leaves have label zero and whose
internal labels are positive. Each child has at most a quarter of its
parent's label. Distinct leaves are at distance equal to the label of
their least common ancestor. Equivalently, each edge has length half
the difference of its endpoint labels.

\paragraph{Distances and prices.}
At height $j$ the distance $h_j$ across the split pays for leaving
a child. We force expected cost $A_j$ online even if the player may
stop for $P_j$. The base prices are
\[
                   h_1=1,\qquad A_1=2,\qquad P_1=4.
\]
For $j\ge2$ put $J=j+6$ and set
\begin{equation}\label{eq:scales}
 m_j=2^{\lfloor\log_2(J^2/8)\rfloor},\qquad
 h_j=P_{j-1},\qquad A_j=\frac{m_j}{2}A_{j-1},\qquad P_j=2A_j.
\end{equation}
The number $m_j$ of trials satisfies
\begin{equation}\label{eq:trials}
               m_j\ge8,\qquad J^2/16<m_j\le J^2/8.
\end{equation}
The $2^k$ ordinary leaves form a complete binary tree whose nodes
at height $j$ have label $h_j$. A new root joins this tree to a
depot leaf $z$ and has label $P_k$. All positive labels are powers of two.
In the list $h_1,\ldots,h_k,P_k$, the first ratio is $4$ and the
remaining ratios are $m_j/2\ge4$ for $2\le j\le k$. This gives the
claimed dyadic binary $4$-HST, including when $k=1$.

\paragraph{Live leaves.}
The \emph{anchor} of a subtree is its leftmost leaf. Initially all
taxis are at $z$ and the set $S$ of live ordinary leaves contains
only the ordinary tree's anchor. The input alone determines $S$.
Inserting $x\notin S$ issues $(z,x)$ and adds $x$ to $S$.
Deleting $x\in S$ issues $(x,z)$ and removes $x$ from $S$.

A random request word $G_j$ acts on a subtree of height $j$ whose
only live leaf at entry is its anchor $a$. Write $b$ for the right
child's anchor. The left child's anchor is $a$.
\begin{itemize}
\item For $j=1$, insert $b$, delete $a$, insert $a$ and delete $b$.
\item For $j\ge2$, insert $b$. In each of $m_j$ trials an independent
fair coin selects a child, which receives a fresh copy of $G_{j-1}$.
Delete $b$ after the last trial.
\end{itemize}
All coins at all levels are sampled independently before play. Word
lengths are deterministic, with $T_1=4$ and $T_j=2+m_jT_{j-1}$.
We may reveal the chosen child at the start of each trial, keeping
future choices hidden.

By induction, every insertion and deletion is legal, and $G_j$
restores the singleton $\{a\}$ in its subtree. At each trial boundary
the only live leaves there are $a$ and $b$. During a trial there is
just one live leaf in the inactive child, so the number live in the
subtree is between one and $j+1$. In particular $|S|\le k+1$.

\subsection{The vacancy game}\label{sec:game}

Until a lazy schedule sends a depot taxi to a vacant ordinary pickup,
one live leaf is vacant, each other live leaf holds one taxi and the
remaining taxis are at $z$. This holds initially. Before an insertion
$|S|\le k$, so a taxi at $z$ can fill the new leaf. Deleting an
occupied leaf returns its taxi to the depot for free. On deletion
of the vacant leaf $x$, dispatch from another live leaf $y$ transfers
the vacancy to $y$ at cost $d(x,y)$. Dispatch from $z$, when possible,
costs $P_k$ and ends the invariant.

Consider a call to $G_1$ with the vacancy initially at $a$.
If both ordinary pickups use taxis in the subtree, the moves are forced.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Request & $(z,b)$ & $(a,z)$ & $(z,a)$ & $(b,z)$\\
\midrule
Live set after service & $\{a,b\}$ & $\{b\}$ & $\{a,b\}$ & $\{a\}$\\
Vacancy after service  & $a$ & $b$ & $b$ & $a$\\
Empty travel           & $0$ & $1$ & $0$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
While the one-vacancy invariant holds, a call entered with the vacancy
outside its subtree costs the lazy schedule nothing. In particular,
all four requests above are then free.

In the \emph{isolated game} on $G_j$, the vacancy starts at $a$.
It stays put until deleted, when it must move to a remaining live
leaf of the subtree and pay the distance. At any time, including
when a request is revealed, the player may instead pay $P_j$ in
addition to all costs so far and end the game. A completed play
without stopping returns the vacancy to $a$.

At the top level the first depot dispatch to a vacant ordinary pickup
pays the stopping fee. We stop the game and discard any further taxi
costs, so the game costs at most as much as the lazy schedule.
Conversely, every no-stop play gives a taxi schedule of the same cost
and returns the fleet to $z$. A stop adds no request to the input.

\section{The online cost}\label{sec:online}

A player can leave a child after seeing part of its word. Conditioning
on staying would bias the law of that word. Instead, the first crossing
pays for a stop in the child game.

\begin{lemma}\label{lem:online}
The least expected online cost in the isolated game on $G_j$ is $A_j$,
even with the stopping option and arbitrary prior information
independent of the fresh coins of $G_j$.
\end{lemma}

\begin{proof}
Completing $G_1$ forces two moves of length one, and stopping costs
at least four. For the induction step write $m=m_j$ and $A=A_{j-1}$.
Crossing between children costs $h_j=2A=P_{j-1}$, precisely the
child's stopping price. The parent stopping price is $P_j=mA$.

At an active boundary with $r$ trials left, before the next toss,
we claim a conditional expected cost of at least $rA/2$ from either
anchor, including the final deletion. This holds for $r=0$. Suppose
$1\le r\le m$ and it holds for $r-1$. Stopping before the toss
already pays enough.

Let $E$ be the event of a parent stop during the next trial, and let
$C$ be the movement cost incurred in the trial up to completion or
that stop, excluding the stopping fee. The charge for this trial is
\[
                            C+2A\,\ind_E .
\]
On $E$ the unused part of the fee covers the desired continuation bound,
since
\begin{equation}\label{eq:budget}
         mA-2A\ \ge\ (r-1)A/2 \qquad (1\le r\le m).
\end{equation}
This needs only $m\ge3$. We chose $m\ge8$ for fourfold separation.
On $E^c$ the induction on $r$ applies from either ending anchor
because all future choices are still hidden.

With conditional probability $1/2$ the trial selects the child
containing the vacancy. Given this choice, a child strategy follows
the parent until completion, stopping at the first crossing or
parent stop if either occurs. A crossing costs $2A$ even if the
parent later stops. A parent stop before any crossing contributes
$2A$ to the charge. Thus the charge covers the child strategy on
every realization. By induction on height the strategy costs at least
$A$ in expectation, without conditioning on survival. The other choice
has nonnegative charge. Adding the expected charge of at least $A/2$
to the continuation bound proves the claim.

Stopping before the initial insertion costs $P_j$. Otherwise the
vacancy starts the trials at $a$, so the lower bound is $mA/2=A_j$.
Equality is attained by a policy that keeps the vacancy on the left,
plays recursively there and serves right trials locally. The final
deletion of $b$ is free.
\end{proof}

\section{The offline cost}\label{sec:offline}

Let $C_j^*$ be the minimum cost of completing a known word $G_j$
in the vacancy game without stopping, and write $B_j=\E C_j^*$.
These plays concatenate because the vacancy returns to its anchor.
For a depot start, $B_k$ is an upper bound on the expected integral
taxi optimum. A taxi schedule may also serve a vacant pickup from
the depot.

Hindsight identifies the less frequently chosen child. When can
the vacancy enter it?

\begin{lemma}\label{lem:offline}
For every $j\ge1$,
\[
                             B_j\le\frac{64}{j+6}A_j.
\]
\end{lemma}

\begin{proof}
We have $B_1=2$. For $j\ge2$ write $m=m_j$, and let $L$ and $R=m-L$
count the left and right trials. If $L\le R$, the schedule keeps the
vacancy on the left and plays optimally without stopping on each left
trial. Right trials and the final deletion are free.

If $R<L$, the schedule waits for the first deletion of $a$.
Every earlier request is free. If the deletion never occurs, the
entire word is free. Otherwise it occurs in a left trial. The taxi
at $b$ serves $a$ for $h_j$, leaving the vacancy at $b$. The rest
of the trial is free. The schedule plays optimally without stopping
in subsequent right trials and serves remaining left trials locally.
At the final deletion of $b$, the taxi at $a$ crosses back for
$h_j$. The cost is at most two crossings plus the no-stop optima
of \emph{all} right trials, including any before the first crossing.

For example, $G_2$ has eight trials and a crossing costs four.
With seven left trials, staying left costs $14$. Switching as above
costs at most $4+2+4=10$, and only eight if the right trial comes first.

Charging all right trials lets us condition just on the $m$ choices
of child. The child words retain their independent laws. Write
$p_m=2^{-m}\binom{m}{m/2}$ for the tie probability. Since $L$ has
the binomial law with parameters $m$ and $1/2$, averaging gives
\begin{equation}\label{eq:minority}
\begin{aligned}
 B_j &\le \E[\min\{L,R\}]\,B_{j-1}+2h_j\Pr(R<L)\\
     &=(1-p_m)\left(\frac m2 B_{j-1}+h_j\right).
\end{aligned}
\end{equation}
Indeed, $\Pr(R<L)=(1-p_m)/2$. For $m=2s$ we have
$\min\{L,R\}=s-|L-s|$ and
\[
 \E|L-s|
  =\frac{2}{2^m}\sum_{i=s+1}^{m}(i-s)\binom mi
  =\frac{m}{2^m}\binom{m-1}{s}
  =\frac m2 p_m .
\]
The middle equality follows by summing
$(2i-m)\binom mi=m\bigl(\binom{m-1}{i-1}-\binom{m-1}{i}\bigr)$.

The estimate $p_{2s}\ge1/(2\sqrt{s})$ holds with equality at $s=1$.
For the induction, the ratio $p_{2s+2}/p_{2s}=(2s+1)/(2s+2)$
has square at least $s/(s+1)$. Thus \eqref{eq:trials} gives
$p_m\ge1/\sqrt{2m}\ge2/J$ for $J=j+6$. With $b_j=B_j/A_j$,
divide \eqref{eq:minority} by $A_j=mA_{j-1}/2$ and use
$h_j=2A_{j-1}$ to obtain
\begin{equation}\label{eq:ratio}
 b_j\le(1-p_m)(b_{j-1}+4/m)
     \le(1-2/J)b_{j-1}+64/J^2 .
\end{equation}
Starting from $b_1=1\le64/7$, the induction closes because
\[
 b_j\le\frac{64(J-2)}{J(J-1)}+\frac{64}{J^2}
      =\frac{64}{J}-\frac{64}{J^2(J-1)}
      \le\frac{64}{J}. \qedhere
\]
\end{proof}

\section{Oblivious inputs and additive constants}\label{sec:blocks}

A single word suffices for $\beta=0$. To absorb any fixed additive
constant we repeat the experiment on the same metric. The algorithm
keeps its memory, but leaving taxis away from the depot is costly.

Let $a$ be the anchor of the ordinary tree. A block consists of the
deterministic prefix
\begin{equation}\label{eq:prefix}
                          (z,a)^k\,(a,z)^k
\end{equation}
followed by a fresh $G_k$. Exponents denote repetition. The live set
applies only to the word after the prefix. If all taxis start the
block at $z$, a lazy schedule serves the prefix for free and restores
that configuration. Lemma~\ref{lem:online} then forces expected cost
at least $A_k$. Otherwise one of the first $k$ pickups draws a taxi
from outside $z$, since none of these rides returns a taxi to $z$.
That pickup alone costs $P_k=2A_k$.

Conditional on the past, a lazy schedule thus pays at least $A_k$
in expectation per block. The offline schedule of Section~\ref{sec:offline}
starts and ends each word with all taxis at $z$ and serves each
prefix for free.
Let $\mu_N$ be the law of $N$ independent blocks. Applying the lazy
simulation once to the whole input for each private tape gives
\begin{equation}\label{eq:average}
 \E_{\sigma\sim\mu_N,\,\mathrm{coins}}\ALG(\sigma)\ge NA_k,\qquad
 \E_{\sigma\sim\mu_N}\OPT(\sigma)\le NB_k\le\frac{64NA_k}{k+6}.
\end{equation}
Averaging \eqref{eq:competitive} over the same distribution yields
\[
                        1\le \frac{64c}{k+6}+\frac{\beta}{NA_k}.
\]
The policy may depend on $N$. Letting the number of blocks grow
proves the integral assertion of Theorem~\ref{thm:taxi}. For each
smaller $c$ and fixed $\beta$, some fixed input violates the guarantee
in expectation over the private coins. No request depends on a dispatch.

This argument also covers words of zero optimum, since it uses only
averages of costs. In fact, on any such word every lazy integral
schedule follows the same multiset trajectory as a zero-cost schedule.
For $\beta\ge0$, a strict violation for the lazy simulation therefore
has positive optimum, and the original schedule costs at least as much.

For a start at any $k$ distinct ordinary leaves, a single preliminary
sequence takes one passenger from each to $z$ in fixed order before
the first block. The lazy and offline schedules both pay zero.

\section{Divisible taxis}\label{sec:fractional}

A fractional policy may spread a deficit over many leaves. We couple
a single random vacancy to these deficits. Since a stopped play has
no vacancy, each deficit need only bound the corresponding vacancy
probability from above.

\subsection{Using local mass first}

The simulation of Section~\ref{sec:lazy} extends to divisible mass.
Fix the algorithm's tape. Let $\Phi$ be the minimum transport cost
between the real and simulated fleets. In an optimal plan, mark
the portions supplying the simulated unit. The real policy can
draw their partners and match the two arrivals for free. By the
triangle inequality the real cost plus the change in $\Phi$ is at
most the simulated cost.

Suppose the plan selects remote mass while leaving mass unused at
$s$. For equal portions of size $\varepsilon$ from a selected pair
$(x,y)$ and an unused pair $(s,y')$, the policy takes the mass at
$s$ in place of that at $x$ and rematches $x$ to $y'$.
Inequality~\eqref{eq:exchange} times $\varepsilon$ pays for the exchange.
Each maximal exchange exhausts a selected remote portion or an
unused local one and creates neither. Finitely many exchanges thus
give local service of $\min\{1,X_s\}$ when $X_s$ is present at $s$.
By composition of transport plans, extra simulated transport increases
$\Phi$ by at most its cost. The real policy can therefore be lazy.

\subsection{A vacancy dominated by the deficits}

When a word starts with all mass at $z$, ordinary mass stays on
the live set, with $0\le X_x\le1$ at each live leaf. An insertion
places one unit at a fresh leaf and a deletion uses all mass at its
pickup. For a fixed observed prefix and a fixed tape of the fractional
policy, we construct an auxiliary online play of the vacancy game
whose probabilities satisfy
\begin{equation}\label{eq:deficit}
 \pi_x=\Pr(\text{still playing with vacancy at }x),
 \qquad 0\le\pi_x\le1-X_x\quad(x\in S).
\end{equation}
Initially $\pi_a=1$. The missing probability $1-\sum_{x\in S}\pi_x$
is the probability that play has stopped.

\paragraph{Insertion.}
An insertion leaves every surviving vacancy in place and gives the
new leaf probability zero. If the depot supplies less than one unit,
drawing the balance from old leaves only increases their deficits.

\paragraph{Deletion of $x$.}
Just before service the deficit is $\delta=1-X_x$. The amounts
$f_y$ drawn from other sources $y$, including $z$, satisfy
$\sum_{y\ne x}f_y=\delta$. If $\delta=0$, then $\pi_x=0$ and the
vacancy cannot move. Otherwise, given a surviving vacancy at $x$,
the player samples $y$ with probability $f_y/\delta$. The vacancy
moves to $y$ if it is ordinary and play stops if $y=z$. A vacancy
elsewhere stays put. In this positive-deficit case the probability
at an ordinary $y$ increases by $\pi_x f_y/\delta\le f_y$ and its
deficit by $f_y$, preserving \eqref{eq:deficit}.

Since $d(x,z)=P_k$, the expected game charge at this deletion for
$\delta>0$, including the cost of stopping, is
\[
        \frac{\pi_x}{\delta}\sum_{y\ne x} f_y d(x,y)
                  \le \sum_{y\ne x} f_y d(x,y).
\]
Insertions and deletions with zero deficit incur no game charge.
Thus for each word the expected game cost is at most the fractional
cost. The auxiliary player uses only the observed prefix and independent
randomness. Applying Lemma~\ref{lem:online} for each auxiliary tape
and averaging gives expected fractional cost at least $A_k$ from the
depot. The lazy simulation extends this bound to policies that pay
for transport before the first request.

\subsection{The cost of carrying mass into a word}

One lazy simulation spans all blocks. Let $\alpha$ be the mass outside
$z$ just after the prefix \eqref{eq:prefix}. If there were $v$ units
at $z$ just before its last $k$ rides, those rides deposited $k$ units
at $z$ and left $k-\alpha$ there. They drew $v+k-(k-\alpha)=v+\alpha$
units from $z$ to serve pickup $a$, so the prefix costs at least
$\alpha P_k$.

From the depot one could pay $\alpha P_k$ to recreate the entering
configuration and then imitate the policy with its past memory.
Conditional on the history through the prefix, the word is fresh.
The one-word bound thus gives expected cost at least $A_k$ for the
actual prefix and word together.
The integral offline policy is unchanged. This proves
\eqref{eq:average} for fractional algorithms and hence the same lower
bound on $c$. The initial rides from distinct locations also work for
the lazy fractional simulation. This completes the proof of
Theorem~\ref{thm:taxi}. Since the fractional optimum is at most the
integral optimum, the lower bound also holds against that benchmark.

\section{The number of leaves}\label{sec:size}

The smallest positive distance is one, the ordinary diameter is $h_k$,
and the aspect ratio of the full tree is
\[
                     P_k=4\prod_{j=2}^k(m_j/2).
\]
Thus $\log P_k=\Theta(k\log k)$ by \eqref{eq:trials}. The spread is fixed
as the number of blocks grows. With fewer leaves we reduce the
height while keeping the fleet size fixed.

\begin{proof}[Proof of Corollary~\ref{cor:size}]
Let $r=\min\{k,\lfloor\log_2(n-1)\rfloor\}$. The height-$r$
construction still uses $k$ taxis and $k$ rides each way in
\eqref{eq:prefix}. If $2^r+1<n$, the extra leaves are children of
the root, at distance $P_r$ from every other leaf. No request uses
them. The resulting tree is still a $4$-HST.

The one-vacancy simulation needs at most $r$ taxis away from the
depot because at most $r+1$ leaves are live. Extra depot taxis
allow an exit only at the price $P_r$ already allowed in
Lemma~\ref{lem:online}. The deficit argument uses the same depot
distance $P_r$, and the prefix calculation still uses total mass $k$.
Thus \eqref{eq:average} holds with $A_r,B_r$ in place of $A_k,B_k$
and denominator $r+6$, proving the claim.
\end{proof}

\section*{Finite checks}

Both costs refer to one word with all taxis initially at the depot.
The online dynamic program minimizes expected cost over all dispatches
after observing each request. The offline column gives the mean of
the physical taxi optima, computed on integral fleets by the lazy
reduction. Sharing suffix laws avoids enumerating $2^{72}$ words at
height three.
\begin{center}
\begin{tabular}{@{}rrrrl@{}}
\toprule
$k$ & Requests & Words & Online & Offline\\
\midrule
$1$ & $4$   & $1$      & $2$  & $2$\\
$2$ & $34$  & $2^8$    & $8$  & $245/32$\\
$3$ & $274$ & $2^{72}$ & $32$ & $17187232254687302462297/2^{69}$\\
\bottomrule
\end{tabular}
\end{center}
An auxiliary calculation allows the vacancy to switch children at
trial boundaries. At height three we compare only its word count and
mean cost with the taxi calculation. For $k\le2$ we also compare full
terminal-cost histograms and check lazy against unrestricted offline
dispatch on every prefix.

For $k\le3$ the program checks two successive integral blocks with
prefixes and tests \eqref{eq:deficit} and the one-step cost bound on
a half-unit grid of masses, draws and probabilities. It checks the
induction inequalities through height $256$. The proofs for general
heights and real masses are given in the paper. The entropy and permutation
examples play no role in the proof.

\section*{Formalization}
An accompanying Lean~4 library (\texttt{HardKTaxiHST}) formalizes
Theorem~\ref{thm:taxi}, Corollary~\ref{cor:size}, Lemma~\ref{lem:online},
and Lemma~\ref{lem:offline}, covering both integral and fractional online
algorithms with arbitrary memory and paid voluntary transport, both
common-depot and distinct initial taxi placements, and both integral and
fractional offline benchmarks. Three scope details should be noted.
First, Lemma~\ref{lem:online} is formalized pointwise after conditioning
on independent prior information, parameterized by deterministic histories
(\texttt{hist}) and finite-step behavioral strategies
(\texttt{BehavVacStrat}), rather than introducing an abstract external
prior probability space variable~$Z$. Second, Corollary~\ref{cor:size}
directly establishes the explicit ratio
$(\min\{k,\lfloor\log_2(n-1)\rfloor\}+6)/64$, from which the
asymptotic bound $\Omega(\min\{k,\log n\})$ follows immediately.
Third, the dynamic-programming, histogram, and half-unit grid checks of
the Finite checks section remain handled by the standalone script
\texttt{verify.py}.

\section*{Acknowledgments}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}